\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.12in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage{booktabs}
\usepackage{enumitem}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\card}[1]{\lvert#1\rvert}
\title{Two sites per input: a uniform bound for the Erd\H{o}s--Sur\'anyi divisibility problem}
\author{John Tripodo}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let \(A\) be a set of \(n\) distinct integers between \(2\) and \(W\).
In every interval of \(W\) consecutive integers one can select at most
\(2n\) distinct sites whose product is divisible by the product of \(A\).
This gives the unrestricted upper bound \(g(n)\le 2n\) in Erd\H{o}s
Problem~708. The proof gives a simultaneous bound at every prime-power
layer. Its combinatorial part pays for the two largest prime bases
of each input and distributes the smaller bases using two colors and
Hall matchings. The only all-prime input is a comparison between
rough integers in a shifted interval and positive rough integers with
two distinct prime factors. We prove that comparison by a signed sieve
induction with exact finite certificates. A Lean formalization proves
the direct existence statement and the least-size bound without
additional hypotheses.
\end{abstract}

\section{The interval problem}
\label{sec:intro}
How many sites in a shifted interval are needed to reproduce a given
product? Counting multiples of each prime power in the whole interval is
easy. Choosing a small common subset that preserves those counts is the
problem. A site can pay many prime-power demands at once, but a careless
choice can spend the same site more than once on the same prime.

For \(r\) prime and \(j\ge 1\), put
\[
 d_{r,j}(C)=\#\{c\in C:r^j\mid c\}.
\]
We call this the \emph{layer count} at \(r^j\). For nonzero integers the
valuation of a product at \(r\) is \(\sum_{j\ge1}d_{r,j}(C)\).
Matching each layer separately is stronger than matching the sum.
For example, with \(A=\{30,42\}\) in \([101,142]\), the choice
\(\{126,130\}\) has product divisible by \(30\cdot42\), but provides
only one multiple of~\(3\). The choice \(\{120,126\}\) pays every
layer of \(A\).

\begin{theorem}[Uniform factor-two bound]\label{thm:main}
Let \(W\in\mathbb Z_{\ge0}\), let \(A\subseteq\{2,\ldots,W\}\), and let \(I\)
be an interval of \(W\) consecutive integers, with arbitrary integer
starting point. There is a set \(B\subseteq I\) such that
\[
 \card{B}\le 2\card{A},
 \qquad d_{r,j}(B)\ge d_{r,j}(A)\quad (r\text{ prime},\ j\ge1).
\]
In particular, \(\prod_{a\in A}a\) divides \(\prod_{b\in B}b\).
\end{theorem}

In the original problem take \(W=\max A\) and a positive interval.
Thus \(2n\) is a valid universal cap for \(n\) inputs, and the least
universal cap \(g(n)\) satisfies \(g(n)\le2n\). The theorem concerns a
cap, not a claim that every instance has optimum \(2n\). The difference
between the cap and a literal fixed cardinality is discussed in
Section~\ref{sec:context}.

The proof proceeds in two pieces. First we show, without analytic
estimates, how to pay all prime layers once each sufficiently composite
input has a distinct, accurately placed fallback site. The placement
needs just one comparison from sieve theory. Second we prove that
comparison for every prime, width, and signed shift. The numerical
work certifies finitely many inequalities used in an induction; it does
not bound the widths covered by the theorem.

The two places per input come from two matchings, one for each color.
The difficulty is to make those matchings pay for the two largest
prime-power blocks as well. A fallback site is a way to finish a
matching without abandoning an occupied site where a large block
has already been paid.

\begin{lemma}[Shifted rough-number comparison]\label{lem:rough}
For a prime \(p\), let \(R_p(J)\) count integers of \(J\) with no
prime divisor at most \(p\). If \(J\) consists of \(N\) consecutive
integers, then \(R_p(J)\ge Q_p(N)\), where \(Q_p(N)\) counts the
positive integers at most \(N\) that avoid all prime divisors at most
\(p\) and have at least two distinct prime divisors.
\end{lemma}
For \(N\le p^2\) the right side is zero. The proof for all larger \(N\)
is given in the analytic part below. Notice that the filter includes
\(p\) itself. In the combinatorial argument this is what fixes the
exponent of the last retained prime, not just its presence.

\section{The allocation argument}
\label{sec:allocation}

\subsection{One exact fallback per input}
Initially suppose \(0\notin I\). Factor each input into whole prime
powers and order the blocks by their prime bases. An input with at least
three distinct prime bases is called \emph{high}. Its two largest-base
blocks are its \emph{owner blocks}; the initial list of remaining blocks
is its \emph{retained prefix}. The other inputs are called \emph{low}.

A prefix with product \(d\) and largest base \(p\) can be placed at a
site \(x\in I\) if \(d\mid x\) and \(x/d\) is free of primes at most
\(p\). This says precisely that the factorization of \(|x|\) through
\(p\) is the given prefix, including the exponent at \(p\).

\begin{lemma}\label{lem:fallback}
Each high input \(a\) has a fallback site \(x_a\in I\) for its retained
prefix, and these fallback sites can be chosen pairwise distinct.
\end{lemma}
\begin{proof}
For a requested prefix \(d\) with last base \(p\), set
\(N=\lfloor W/d\rfloor\). The inputs whose retained prefixes extend
\(d\) give distinct quotients \(a/d\in[1,N]\) with no prime divisor
at most \(p\) and at least two distinct larger bases, namely their
owners. In the target, the multiples of \(d\) supply at least \(N\)
consecutive quotients, so Lemma~\ref{lem:rough} gives enough places
for all these requests. The placement lists of two comparable prefixes
are nested; those of incomparable prefixes are disjoint. In any
subcollection of requests keep the distinct minimal prefixes in prefix
order. Their placement lists are disjoint, and every request in the
subcollection extends one of them. The shortest prefix therefore supplies
the quota even when comparable prefixes have identical lists.
Hall's theorem gives the required injection.
\end{proof}

\subsection{A one-color discrepancy bound}
Color the primes alternately red and blue, starting with red at~\(2\).
Let \(R\) be a prefix of the primes of one color. Write \(S_R(J)\)
for the count of integers of \(J\) avoiding all divisors in \(R\),
and \(S_R(t)=S_R([1,t])\). Let \(\Psi_R(t)\) count the survivors
in \([1,t]\) whose prime divisors are all at most \(\max R\); use
\(\Psi_\varnothing(t)=1\) for \(t\ge1\). Thus \(1\) always counts
as a smooth survivor.

\begin{lemma}\label{lem:color}
For every interval \(J\) of \(t\ge1\) integers,
\[
 -\Psi_R(t)\le S_R(J)-S_R(t)\le \Psi_R(t)-1.
\]
\end{lemma}
\begin{proof}
Induct on the number of tests in \(R\); the empty filter is immediate.
If \(t<\max R\), the lower bound is automatic because every positive
survivor in \([1,t]\) is smooth. For the upper bound drop the primes
above \(t\). This does not change the positive count, can only increase
the shifted count, and uses a shorter filter with no larger smooth
reserve. We may therefore take \(t\ge\max R\).

Partition the excluded integers by their first divisor \(r\in R\).
After dividing the \(r\)-grid by \(r\), its earlier tests form the filter
\(R_{<r}\) in a quotient interval of length \(k=\lfloor t/r\rfloor\ge1\)
or \(k+1\). Comparing with \([1,k]\) by induction, its signed difference
has absolute value at most \(\Psi_{R_{<r}}(k)\): an extra endpoint can add
one survivor, paid for by the \(-1\) in the upper bound.

If \(r\ne2\), multiply each of these reserved positive quotients by
the prime immediately before \(r\) in the full prime sequence.
That prime has the other color, exceeds every element of \(R_{<r}\),
and is smaller than \(r\). The products are smooth survivors in
\([1,t]\). The reserve families for different \(r\) are disjoint,
since the predecessor is their largest prime divisor. For the unpaired
test \(2\), the shifted quotient count has no deficit and has excess
at most one, paid by the reserved integer \(1\). The original
survivor difference is the negative sum of the excluded differences.
Thus~\(1\) can pay the lower bound but is unused in the upper bound.
\end{proof}

\subsection{Owner slots, with unsafe sites removed}
Split a high input's retained prefix by color. Each part is a \emph{ticket},
including the empty part with product~\(1\). There is one ticket of
each color per high input. An owner block \(P=p^e\) has one exact slot
at every site \(x\) with \(v_p(x)=e\). Remove such a slot if \(x=x_{a'}\)
is the fallback for a high input \(a'\) whose retained prefix contains
\(P\). We call the removed slots \emph{blocked}. This deletion will
prevent an owner payment from using a layer needed by a fallback ticket.

For a fixed color, a ticket of product \(h\) belonging to an input with
owner \(P\) can use an unblocked exact slot of \(P\) if \(h\mid x\)
and, for \(h>1\), the quotient by \(hP\) avoids that color's primes below
the last base \(s\) of \(h\). This is a cylinder on the ordered list of
color-prime factors with repetitions after removing \(p\): it prescribes
a prefix, not an exact exponent at the final base \(s\). The cylinders
are nested or disjoint even after the common deletion.

\begin{lemma}\label{lem:local}
At every exact owner block and for each color, the incident tickets have
an injective matching to their eligible unblocked slots.
\end{lemma}
\begin{proof}
Fix a requested nonempty ticket prefix \(h\) with final base \(s<p\).
Let \(t=\lfloor W/(hP)\rfloor\), \(k=\lfloor t/p\rfloor\), and let
\(R\) be the color filter strictly below \(s\).
The incident inputs whose tickets extend \(h\) give distinct positive
quotients \(a/(hP)\le t\) avoiding \(R\) and \(p\). Each quotient has
a prime factor above \(s\), since the input has two owners.

A blocked slot in this cylinder maps to the quotient \(a'/(hP)\) of
its fallback input. The slot and \(a'\) agree through \(p\), because
\(P\) is retained by \(a'\). Hence this quotient meets the same tests.
It also carries another prime above \(s\). The images are distinct,
and none is a genuine owner quotient: in \(a'\), \(P\) is retained
rather than an owner. This counts blockers and true requests as
distinct members of the same positive comparison set.

Choose \(t\) consecutive quotients on the target \(hP\)-grid.
There are at least \(S_R(t)-\Psi_R(t)\) survivors of \(R\).
Among them at most \(S_R(k)+\Psi_R(k)\) are divisible by \(p\)
when \(k\ge1\), by Lemma~\ref{lem:color} and the possible extra point
of the divided grid. For \(k=0\) this number is at most one.
The positive exact-slot comparison set has \(S_R(t)-S_R(k)\)
members, where \(S_R(0)=0\). Neither type of quotient can use its
\(\Psi_R(t)\) smooth survivors. They also cannot use the disjoint
reserve \(su\), where \(u\) ranges through the \(\Psi_R(k)\) smooth
survivors if \(k\ge1\), or the reserve \(s\) if \(k=0\). These are
valid members: \(s<p\), the filter stops before \(s\), and
\(t>s\) because this prefix was requested. They lack any prime
above \(s\). The two reserves pay exactly the two possible losses.
The same bound thus holds on the whole cylinder before deletion,
and subtracting its blockers leaves the true quota.

For \(h=1\), the whole exact \(P\)-grid provides at least
\(t-\lfloor t/p\rfloor-1\) sites with \(t=\lfloor W/P\rfloor\).
Both types of quotient avoid \(p\) and omit \(1\), so their combined
number is at most that many. In every subcollection the distinct minimal prefixes in prefix order
have disjoint cylinders. Each quota covers all requests extending its
prefix, including repeated tickets and longer prefixes with identical
lists. Hall's theorem gives the matching.
\end{proof}

\subsection{Pair proposals and keep occupied sites}
Apply Lemma~\ref{lem:local} at each owner in each color, obtaining two
local systems of proposals. At a given owner pair up its red and blue
proposals: first pair any proposals to the same slot, then pair the
rest arbitrarily. This is possible because each color supplies one
proposal per incident input. Every appearance of a particular slot
now belongs to a single pair.

A ticket is adjacent to the proposal pair at either of its two owners.
For any subset with \(r\) red and \(b\) blue tickets, the neighboring
pairs number at least \(2r\) and at least \(2b\), because a pair
has at most one proposal of each color. This is at least \(r+b\), so
Hall's theorem matches tickets injectively to pairs. There is one
pair for each owner occurrence, and hence as many pairs as tickets.
Every pair is used. No exact slot is used twice, and each owner
has secured one distinct exact slot per occurrence of its block.

We now keep all the owner payments but do not necessarily keep every
associated ticket at its proposed site. At each occupied site keep
only the ticket of the smallest owner base there. Its primes are
strictly smaller than every owner present at that site. These retained
ticket assignments form a partial matching in each color. Discard all
other proposal edges. To the retained edges add only the fallback edges of Lemma~\ref{lem:fallback} to each color's graph and
augment both matchings to full size. The fallback edges alone can
match all tickets of that color, so augmentation is possible, and
an augmenting path never makes a previously matched right vertex
unmatched. In particular every site with an owner payment stays
in at least one of the final matchings.

At a fallback site the relevant ticket contains no owner prime
already paid there: if such a prime occurred in the ticket, exactness
through the retained prefix would put the corresponding exact block
in that fallback input, so the slot would have been blocked.
The final two matchings use at most two sites per high input.
At a site, the owners have distinct bases, the two colors have
disjoint bases, and no ticket repeats an owner base. Therefore no
prime layer at a site is charged twice, and all layers demanded by
the high inputs are paid.

\subsection{Complete the low inputs}
Process each remaining prime-power block once. If the new block
creates a layer shortage, let \(r^j\) be the highest short layer of
that block. All existing deficits are at most one. The whole interval
contains at least \(\lfloor W/r^j\rfloor\) multiples of \(r^j\);
the total input demand at that layer is at most this number because
the inputs are distinct in \([2,W]\). Thus an unused multiple exists.
Add it; it pays every short layer at or below \(j\). Each low input
has at most two blocks, so the final selection costs at most
\(2\card A\) sites.

For the simultaneous statement when \(0\in I\) and \(W\ge1\),
translate \(I\) by \(2W!\), apply the zero-free result, and translate
back. Membership in every relevant \(r^j\Z\) is preserved because
\(r^j\le W\) divides \(W!\); larger layers have no input demand.
For product divisibility alone, the one-site choice \(\{0\}\) already
works if \(A\ne\varnothing\). If \(A\) is empty, take the empty set.
This finishes Theorem~\ref{thm:main} conditional on
Lemma~\ref{lem:rough}, which we prove next.

\section{Uniform comparison for the inclusive sieve}\label{sec:inc-sieve}

For every integer cutoff \(u\ge1\), let \(C_u(s,T)\) count the integers in the real half-open interval
\([s,s+T)\) divisible by no prime at most \(u\). For \(J=[s,s+N)\cap\mathbb Z\) with integral \(s,N\), \(C_p(s,N)=R_p(J)\) in Lemma~\ref{lem:rough}. Write \(Q_p(N)\) for
the number of integers in \([1,N]\) that pass the same sieve and have
at least two \emph{distinct} prime factors. Our aim is
\begin{equation}\label{eq:inc-target}
 Q_p(N)\le C_p(s,N)\qquad
 (p\ \text{prime},\ N\in\mathbb N,\ s\in\mathbb Z).
\end{equation}
Only \(N>p^2\) needs proof. At \(p=2\) the left side is at most
\(\lceil N/2\rceil-1\), by omitting \(1\), and the right side is at
least \(\lfloor N/2\rfloor\).

The difficulty is uniformity as \(\log N/\log p\) tends down to \(2\).
In that range one cannot afford a fixed loss in a lower sieve bound.
We shall bound the two signs of the error together, and transport a
signed correction from one prime to the next. The correction is chosen
so that a first-order error in the location of the prime cancels
\emph{before} we take absolute values.

\subsection{The exact recurrence and the inputs}

Put \(V_n=V(n)=\prod_{q\le n}(1-1/q)\), with \(q\) prime, and set
\[
 D_n(s,T)=V_n-C_n(s,T)/T,\qquad T>0.
\]
Thus \(D_n\) is a shortfall, and \(-D_n\) is an excess. At a prime \(p\),
the multiples of \(p\) still present just before sieving by \(p\)
correspond exactly, by division by \(p\), to the previous survivors in
\([s/p,(s+T)/p)\). Consequently
\begin{equation}\label{eq:inc-step}
 D_p(s,T)=D_{p-1}(s,T)-p^{-1} D_{p-1}(s/p,T/p).
\end{equation}
At a composite index nothing changes. In particular, a bound for one
sign needs the \emph{other} sign at the shorter length. No rounding of
either endpoint, or restriction on the sign of \(s\), is permitted
in this recurrence.

Here are the precise input estimates used below. We specify the
argument convention to distinguish a size from its logarithm.
Take \(Y=250000\), \(\kappa=e^{-\gamma}\), and write
\[
 E(X)=\sum_{n\le X}\frac{\Lambda(n)}n-\log X+\gamma,\quad
 F(X)=\int_1^X E(v)\frac{dv}{v},\quad
 B(Y)=\sum_{n\le Y}\frac{\log n}{n}-\frac{(\log Y)^2}{2}.
\]
In particular \(E(p)\) includes the jump at \(p\). The arithmetic
estimates of Appendices~\ref{app:normalization} and~\ref{app:certificates} and the normalization of the product are used in the form
\begin{align}
 &\pi(n)\log n\le1.3n\quad(n\ge5),\qquad
   \pi(n)\log n\ge .9 n\quad(n\ge27),\qquad
   |E(n)|\le .11\quad(n\ge41),\label{eq:inc-prime}\\
 &-.292\le B(Y)-F(X)\le-.231\quad(X\ge Y),\qquad
   V_n\log n\longrightarrow\kappa.\label{eq:inc-prim}
\end{align}
Here \(n\) is integral and \(X\) real. Boundedness of \(E(X)\) for
large real \(X\) follows already from the integer bound. Note that
\(B(Y)\) is a finite sum with a specified subtraction, not an
unspecified limiting constant. The finite anchor gives
\begin{equation}\label{eq:inc-anchor}
 |E(Y)|\le .001,\qquad -.262\le B(Y)-F(Y)\le-.259 .
\end{equation}
The input \eqref{eq:inc-prim} requires no rate in the product limit.
The finite certificate interfaces for these assertions and for the
profile comparisons are identified at the end of the section.

\subsection{The clock and the signed correction}

Use \(\ell_n=\kappa/V_n\). In a prime step let
\[
 x=\log p,\qquad \ell_0=\ell_{p-1},\quad \ell_1=\ell_p,\qquad
 \ell_0=(1-1/p)\ell_1 .
\]
Inside the step interpolate in \(\ell\in[\ell_0,\ell_1]\); put
\(D=\ell-x\). For \(600<p\le Y\) the finite certificate gives
\begin{equation}\label{eq:inc-ramp}
 x\le\ell_0\le\ell_1\le x+.06,\qquad
  .041\le\sum_{\substack{600<q\le Y\\ q\ {\rm prime}}}\frac{.064}q\le .043 .
\end{equation}
Also \(3/20\le1/\ell_{600}\le5/32\). Hence \(x\ge6.39\) and
\(\ell\ge6.4\) at all the steps in question.

We first derive the clock estimates above \(Y\). For \(n\ge Y\) write
\(u=\log n\) and
\[
 A(n)=\sum_{2\le k\le n}\frac{\Lambda(k)}{k\log k}.
\]
The total weight \(\sum \Lambda(k)/k\) on proper prime powers
\(k>Y\) is at most \(.016\). Indeed, the terms of a fixed prime
base \(q\) are bounded in sum by
\(\log(q)\,q/((q-1)\max(Y,q^2))\), by geometric summation.
For \(2,3,5,7,9\) use \(q/(q-1)\le2\), including \(9\) harmlessly;
for odd integers from \(11\) through \(499\) use \(1.1\).
For odd \(q\ge501\) put \(U(v)=(\log v+2)/(2v)\). The inequality
\(\log(q/(q-2))\le2/(q-2)\) gives
\[
 U(q-2)-U(q)\ge\frac{\log q}{q(q-2)}
             \ge\frac{\log q}{q(q-1)} .
\]
Thus the sum is at most
\((5\cdot2+245\cdot1.1)6.5/Y+8.5/998<.016\).
Expanding the logarithm of each finite Euler factor now gives
\[
 0\le-\log V_n-A(n)\le .016/u.
\]
Only powers \(q^a>n\) with \(q\le n,\ a\ge2\) are missing, and their
logarithmic weights are \((\log q)/[q^a\log(q^a)]\).

It follows that \(A(n)-\log\log n\to\gamma\). Partial summation,
or integration of \(dA(e^v)=(dv+dE(e^v))/v\), gives
\[
 A(n)-\log u-\gamma=\frac{E(n)}u-
              \int_u^\infty E(e^v)\frac{dv}{v^2}.
\]
The endpoint convention is right-continuous; the tail begins
\emph{after} the jump. Integrating by parts with
\(F(e^v)-F(n)\), whose absolute value is at most \(.061\), bounds the
last integral in absolute value by \(.061/u^2\).
For \(p>Y\), use \(A(p-1)=A(p)-1/p\) at the old endpoint. With
\(e=E(p)\), this proves
\[
 x\log(\ell_0/x)\ge e-x/p-.061/x,\qquad
 x\log(\ell_1/x)\le e+.016+.061/x .
\]
In particular
\begin{equation}\label{eq:inc-drift}
 \ell_0-x\ge e-x/p-.061/x,\qquad \ell_1-x\le e+.025 .
\end{equation}
For the first inequality use \(\log r\le r-1\); for the second use
\(\log r\ge 1-1/r\) and \(x\ge12.2\), so
\(\ell_1-x\le (e+.021)/(1-(e+.021)/x)\le e+.025\).
Here and below \(x^2/p\le .02\) and \(x/p\le .0005\) for \(p>Y\);
both follow by monotonicity from \(12.2\le\log Y\le13\).
Thus \(|D|\le .16\), and \(\ell>12\) on this second range.

Define \(K_{600}=0\), keeping \(K\) unchanged at composite steps and
setting, at primes,
\begin{equation}\label{eq:inc-K}
 K_p-K_{p-1}=
 \begin{cases}
 .064/p,&600<p\le Y,\\
 (x/p)(E(p)-x/(2p)),&p>Y .
 \end{cases}
\end{equation}
To see why this quantity stays small, put \(J=F+E^2/2\).
Between jumps \(J\) is constant, and its jump at \(n\), writing
\(a_n=\Lambda(n)/n\), is \(a_n(E(n)-a_n/2)\). Thus beyond \(Y\)
the change in \(K\) is \(J(n)-J(Y)\) less the jumps at proper
prime powers. Those omitted jumps have total absolute value at most
\(.016(.11+.016/2)<.002\). By \eqref{eq:inc-prim} and
\eqref{eq:inc-anchor}, \(|F(n)-F(Y)|\le.033\). Together with
\eqref{eq:inc-ramp} this gives
\[
 .041-.033-.001^2/2-.002\le K_n
 \le .043+.033+.11^2/2+.002\qquad(n\ge Y).
\]

Interpolate \(K\) linearly in \(\ell\) within each prime step, and
write \(q_*=dK/d\ell\), \(K_0=K_{p-1}\). We have
\begin{equation}\label{eq:inc-K-bounds}
 0\le K\le .09,\qquad K-K_0\le .00011,\qquad
 \ell(q_*-D)\le .08 .
\end{equation}
The first two assertions follow from the bounds above and the jump
sizes. For the third, on the finite range \(q_*=.064/\ell_1\)
and \(D\ge0\). Otherwise \(q_*=x(e-x/(2p))/\ell_1\).
Writing \(D_0=\ell_0-x\), we have
\[
 \ell_0(q_*-D_0)
 =x(e-x/(2p)-D_0)-D_0^2-(x/p)(e-x/(2p))
 \le .061+.01+.0005(.11+.00025).
\]
This is less than \(.08\ell_0/\ell_1\); since \(D\ge D_0\), the
claim follows. It is the signed inequality in \eqref{eq:inc-K-bounds},
rather than a small absolute bound on \(D\), that will pay for the
first-order displacement of the shorter interval.

\subsection{Profiles and a local compensation inequality}

Use the two profiles of Appendix~\ref{app:normalization}. To fix signs,
\(g_-\) belongs to the shortfall \(D_n\) and \(g_+\) to the excess
\(-D_n\). The delayed equations and initial values are
\[
 g_-(t)=\kappa\ (t\le2),\qquad
 g_+(t)=2/t-\kappa\ (.95\le t\le3),\qquad
 (t g_i(t))'=-g_j(t-1),\quad j\ne i,
\]
on the active domains \(t\ge2\) for \(i=-\) and \(t\ge .95\) for
\(i=+\). At an initial point take the right derivative.
We use positivity and monotonicity, and
\(tG(t)\le G(t-1)\) for \(t\ge2\), where \(G=g_-+g_+\).
Define \(m_i=-g_i'\) and \(M_i=-m_i'\) by right derivatives,
setting \(m_-=M_-=0\) below \(2\). On the active domains,
\begin{equation}\label{eq:inc-slope}
 m_i(t)=\frac{g_i(t)+g_j(t-1)}t,\qquad
 M_i(t)=\frac{2m_i(t)+m_j(t-1)}t .
\end{equation}
Both are nonnegative. In particular \(m_-\) jumps from \(0\)
to \(1\) at \(2\); the remaining changes of formula are handled
by one-sided values. Define
\[
 h(t)=.085\left(\frac{3.2}{\max(3.2,t)}\right)^8,\qquad
 d=.025,\qquad r=t-1 .
\]
We give the exact numerical inequality needed for the step. For each
active \(i,t\), choose \(M^*\ge0\) majorizing \(M_j\) on
\([r-d,r+d]\). Choose \(L=0\), or, only if \(t\le9\) and \(r-d\ge2\),
a nonnegative lower bound \(L\) for \(m_i(u-1)\) on the same interval
of \(u\). The choices can be made so that
\begin{align}
 6m_i(t)-3h(t)-t h'(t)
 &>.08m_j(r)+.0128 M^*+1.004h(r-d)+.00011L \notag\\
 &\quad+.09\max\{(t+.16)M_j(r)-3m_j(r)-L,0\}.
 \label{eq:inc-comp}
\end{align}
The derivative of \(h\) at \(3.2\) is taken from the right.

Here is how this assertion reduces to finite inequalities. With mesh
\(1/400\), enclose both profiles through \(9\) by the delayed equation.
On an active cell \([a,b]\) beyond \(2\),
\[
 b g_i(b)=a g_i(a)-\int_{a-1}^{b-1}g_j(v)\,dv.
\]
The trapezoid overestimates the cell average by between \(0\) and
\((b-a)^2/3\). Indeed the delayed cell lies in \([1,\infty)\)
and does not straddle \(2\); there \(0\le g_j''\le4\) on each
smooth piece by the initial formulas and \eqref{eq:inc-slope}
(\(m_-\le1,\ m_+\le2\) on that range).
Use outward rounding and the cap or the reciprocal formula on
the initial cells. On each active cell below \(9\), bound \(m_i\)
from below at its right edge. The contribution of \(h\) is
\(-3h\) below \(3.2\) and \(5h\) above. In the child cell use the
decreasing slopes on their active pieces, the interval \([0,1]\)
across the jump of \(m_-\), and \eqref{eq:inc-slope} with the smallest
active denominator for the curvature. Expand that cell by ten mesh
units on each side for \(M^*\) and the optional credit \(L\).
These are the finite checks of \eqref{eq:inc-comp}; a cell is used
up to but not including its right endpoint.

For clarity, the infinite tail needs no extrapolation of a numerical
table. The table gives \(y^8G(y)\le1000\) on \([5.9,6.9]\) and
\(y^8G(y)\le100\) on \([6.9,8]\). The second bound propagates past
\(8\) by \(G(y)\le G(y-1)/y\) and \(y^7\le(y-1)^8\).
For \(t\ge9\) and \(u\ge t-1-d\), the eighth powers of
\(t/u,t/(u-1),t/(u-2)\) are at most \(3,8,28\), respectively.
Thus
\[
 t^8m_j(u)\le160,\quad t^8m_i(u-1)\le4800,\quad
 t^8(t+.16)M_j(u)\le6000
\]
by \eqref{eq:inc-slope}; in the last step use
\(5120(t+.16)\le6000u\). Take
\(M^*=6000/[t^8(t+.16)]\), \(L=0\).
Since \(h(r-d)\le3h(t)\) and \(t^8h(t)>900\),
\eqref{eq:inc-comp} follows even after dropping \(6m_i(t)\):
\((5-3\cdot1.004)900>.08\cdot160+(.0128+.09)6000\).

\subsection{Propagation between consecutive primes}

Write \(w=\log T\), \(z=1/\ell\) and
\[
 t=z(w+.5+6z),\qquad
 B_i(w,z)=z g_i(t)+z^3\{h(t)-K m_j(t-1)\}.
\]
The moment \(K\) in this notation is evaluated at \(1/z\).
We claim, at \(n=600\) and all subsequent integer cutoffs, that
\begin{equation}\label{eq:inc-directed}
 D_n(s,T)\le B_-(w,1/\ell_n)\quad(t\ge2),\qquad
 -D_n(s,T)\le B_+(w,1/\ell_n)\quad(t\ge.95)
\end{equation}
for every real \(s\) and \(T>0\).
For an inactive minus sign use the elementary bound
\(D_n(s,T)\le V_n\); no estimate is needed for an inactive plus sign.
The initial inequalities are verified below.

Set \(a=1/\ell_1,\ b=1/\ell_0\), so \(a=b-b/p\).
An active parent at \(z=a\) remains active on \([a,b]\), since
\(z\,dt/dz=t+6z^2\) and \(t(a)>0\).
The fixed time of the shorter child at the old cutoff is
\(u=b(w-x+.5+6b)\). We have
\begin{equation}\label{eq:inc-child}
 u-r-Dz=(t-xz)(b/z-1)+6b(b-z).
\end{equation}
In particular \(u\ge r-d\) and, if \(t\le9\), \(u\le r+d\).
Indeed \(0\le b/z-1\le1/(p-1)\), \(6b^2<.16\), and
\(xz=1-Dz\). In the finite range \(0\le Dz\le .06/6.4\);
above \(Y\), \(|Dz|\le .16/12\). For the lower bound the possible
additional loss is at most \(2/(p-1)\); for the upper bound use
\((9+.16)/(p-1)\). These bounds also give \(b^2/z^2\le1.004\).
A plus child, for which \(t\ge2\), has \(u\ge.975\).

Let \(C\) be the bound for the child divided by \(b\):
it equals \(B_j(w-x,b)/b\) if active and \(\kappa\) otherwise.
If \(t\ge xz\), \eqref{eq:inc-child} gives \(u\ge r+Dz\).
If \(t<xz\), the parent must be plus, \(t<1.025\), and both
\(u\) and \(r+Dz\) lie below \(2\), where \(g_-\) is constant.
Thus \(g_j(u)\le g_j(r+Dz)\). Taylor's upper bound on the latter is
\[
 g_j(r)-m_j(r)Dz+\tfrac12 M^*D^2z^2 .
\]
It applies in either direction: subtracting \(M^*v^2/2\) from
\(g_j(v)\) makes it concave on the indicated child interval,
including the downward jump of \(g_-'\) at \(2\); a right tangent
there is a supporting line. Since \(|Dz|\le d\) and \(K_0\ge0\),
\eqref{eq:inc-K-bounds} gives
\begin{equation}\label{eq:inc-childcost}
 C\le g_j(r)-m_j(r)Dz+
 z^2\{\,.0128 M^*+1.004h(r-d)-(K-.00011)L\,\}.
\end{equation}
Indeed \(b^2K_0m_i(u-1)\ge z^2(K-.00011)L\) whenever the child
is active. If it is inactive then \(L=0\), \(g_j(u)=\kappa\);
the bound still holds. The upper restriction on \(u\) is required
only for a nonzero credit \(L\), not for the Taylor estimate.

To compare with \eqref{eq:inc-childcost}, differentiate at fixed \(w\).
Writing \(v=t+6z^2\) and using \(dK/dz=-q_*/z^2\) gives
\begin{align*}
 -\frac{d}{dz}B_i(w,z)
 &=g_j(r)-zq_*m_j(r)\\
 &\quad+z^2\{6m_i(t)-3h(t)-v h'(t)
             +K[3m_j(r)-vM_j(r)]\}.
\end{align*}
The term \(-zq_*m_j(r)\) cancels the displacement
\(-zDm_j(r)\) up to at most \(.08z^2m_j(r)\) by
\eqref{eq:inc-K-bounds}. Since \(t\le v\le t+.16\), \(h'\le0\),
and \(0\le K\le.09\), the remaining loss involving \(K\) is bounded
in units of \(z^2\) by
\[
 .09\max\{(t+.16)M_j(r)-3m_j(r)-L,0\}+.00011L .
\]
Consequently \eqref{eq:inc-comp} proves \(-dB_i/dz>C\)
on the smooth pieces.

There is a directional issue at \(t=3\) for the plus parent.
As \(z\) increases, \(m_-(t-1)\) jumps from \(0\) to \(1\), so
\(B_+\) jumps \emph{down}, taking its post-jump value at the knot.
All other transitions in the active domain are continuous.
Thus \(B_i(w,z)+zC\) is nonincreasing even if a step starts or ends
at a knot: apply the derivative estimate piecewise and include the
one-sided limits. Equivalently, the formal proof uses a right
derivative and a left increment bound. We obtain
\[
 B_i(w,a)\ge B_i(w,b)+(b-a)C
            = B_i(w,b)+bC/p .
\]
This is exactly the majorization required by \eqref{eq:inc-step}.
It proves the induction, subject only to its initial value.

\subsection{Initialization at 600}

We spell out what the initial certificate has to prove, since checking
only the grid points as isolated lengths would not suffice. Use the
columns \(F_j,U_j\) of Appendix~\ref{app:certificates}, divided by
their common scale \(10^{16}\) in this paragraph. They bound the
shortfall and excess for \emph{all} \(w\ge j/4\), \(0\le j\le192\).
At \(2\), spacing by two gives either error at most \(e^{-w}\).
For a new prime \(p\), use \(s_p=\lceil4\log p\rceil\), or its
outward-rounded upper version. For \(j\ge s_p\), add the opposite
old column at \(j-s_p\) divided by \(p\) and cap the shortfall by
the new upper density. For \(j<s_p\) use just this cap on the
shortfall and add the old upper density divided by \(p\) to the
excess. This follows from \eqref{eq:inc-step} even for children of
length below one. Beyond \(w=48\), store also bounds on the errors
multiplied by \((w/48)^8\). For an opposite-column contribution take
the larger of its old tail bound and the bound at \(192-s_p\),
multiplied by \(p^{-1}(48/(48-\log p))^8\). Indeed this covers both
\(w-\log p\ge48\) and \(w-\log p<48\). The recurrence is initialized
by the decrease of \(e^{-w}(w/48)^8\) on this tail.

Let \(z_0=1/\ell_{600}\). The last row is checked against the
\emph{more stringent} initial time
\[
 t_0=z_0(w+.2+8z_0).
\]
Specifically in each cell \(j/4\le w<(j+1)/4\) intersecting an
active domain for \(t_0\), the corresponding column is bounded by
the lower enclosure of \(z_0g_i(t_0)+z_0^3h(t_0)\) at the upper
time endpoint. The profiles and \(h\) are nonincreasing.
For \(w\ge48\) the weighted bound is paid by \(z_0^3 h(t_0)\)
alone: \(w/(w+.2+8z_0)\) is increasing, so the weighted right
side is smallest at \(48\). These are finite rational comparisons
using the profile enclosure and bounds for \(z_0\).
Since \(z_0\ge3/20\), we have
\(.5+6z_0\le .2+8z_0\); an active corrected time is therefore
also active at the tested time. As \(K_{600}=0\), this proves the
initial case of \eqref{eq:inc-directed}.

\subsection{What has to be paid at the terminal prime}

Set \(w=\log N,\ x=\log p,\ v=w/x\). We compare counts after
multiplying by \(w/N\). For \(p^2<N\le p^3\) each integer counted
by \(Q_p(N)\) is the product of two distinct primes greater than \(p\):
a third factor, even a repeated one, would exceed the size limit.
The smaller prime \(q\) satisfies \(p<q\le\sqrt N\).
The upper bound of \eqref{eq:inc-prime} gives, for \(p\ge5\),
\[
 \frac{w}{N}Q_p(N)
 \le\frac{w}{N}\sum_{p<q\le\sqrt N}\pi(\lfloor N/q\rfloor)
 \le2.6\sum_{p<q\le\sqrt N}\frac1q .
\]
Here and in what follows \(q\) in a prime sum is prime. To pass
from an integer to \(N/q\), use that \(y/\log y\) is increasing
for \(y\ge5\) and \(\log(N/q)\ge w/2\).

For \(p\ge41\) there is a useful refinement. Let
\(H(n)=\sum_{q\le n}1/q\), \(x_n=\log n\).
For \(n\ge41\),
\[
 H(n+1)-H(n)\le
 \frac{x_{n+1}-x_n+E(n+1)-E(n)}{x_{n+1}} .
\]
This is equality at a prime and the right side is nonnegative
otherwise. Use \(1-x_n/x_{n+1}\le\log(x_{n+1}/x_n)\) and
\(E(n)-.11\le0\) to majorize the right side by the increment of
\(\log x_n+(E(n)-.11)/x_n\).
Telescoping to \(\lfloor\sqrt N\rfloor\) and dropping its nonpositive
endpoint term yields, for \(e=E(p)\),
\begin{equation}\label{eq:inc-cost}
 \frac{w}{N}Q_p(N)\le
 2.6\left(\log(v/2)+\frac{.11-e}{x}\right)
 \le 2.6\left(P(v-2)+\frac{.11-e}{x}\right),\qquad
 P(y)=y/2-y^2/12 .
\end{equation}
For the last inequality use
\(\log(1+r)\le r-r^2/2+r^3/3\) at \(r=(v-2)/2\in[0,1/2]\).
Keeping the signed lower endpoint \(e\) will be important.

For \(N\ge p^3,\ p\ge3\), the positive survivors not counted by
\(Q_p(N)\) include every prime in \((p,N]\). Thus
\begin{equation}\label{eq:inc-prime-credit}
 \frac{w}{N}\big(C_p(1,N)-Q_p(N)\big)
 \ge .9-\frac{(p-1)w}{N}\ge .63.
\end{equation}
Indeed \((\log N)/N\) decreases in the range in question, and
\(3(p-1)\log p/p^3\) decreases from \(p=3\) onwards, where it is
less than \(.27\). It now suffices to compare two survivor counts,
one at \(1\) and one at an arbitrary start.

\paragraph{Small cutoffs.}
For \(3\le p\le600\) the last comparison uses the two finite columns
directly. The long checks are
\((j+1)(F_j+U_j)/4<.60\) on all cells meeting \(w\ge3x\) up
to \(48\), and \(48(F_8^*+U_8^*)<.60\) for the two weighted tail
bounds. They control \(w\) times the discrepancy by \(.60\),
which is sufficient by \eqref{eq:inc-prime-credit}.
For \(2x<w<3x\), the \(p=3\) source is empty since \(5\cdot7>27\).
For every other small prime the tested lower supply on cell \(j\) is
\[
 \tfrac j4(\underline V_p-F_j),
\]
with \(\underline V_p\) a lower density enclosure. It exceeds the
following outward-rounded upper cost at the right edge of the cell:
for \(p<41\) use \(2.6\sum_{p<q,\ 8\log q\le j+1}1/q\)
with the sum restricted to \(q\le600\), sufficient since
\(q\le\sqrt N<p^{3/2}<600\); for \(p\ge41\) use
\(2.6(r-r^2/2+r^3/3+.22/x)\) with
\(r=(j+1)/(8x)-1\). The latter follows from the first bound in
\eqref{eq:inc-cost} and the monotonicity of this cubic. The tests
include all intersecting cells and use the \texttt{SlimAlt} cost.
This discharges \eqref{eq:inc-target} for \(p\le600\), with equality
\(N=p^3\) assigned to the long comparison.

\subsection{Terminal estimates above 600}

At the endpoint put \(a=1/\ell_p\), \(D=\ell_p-x\),
\(t=a(w+.5+6a)\), and again \(e=E(p)\). From the clock estimates,
\[
 .975\le ax\le1.025,\qquad
 .89(w+.5+6a)\le w\quad(w\ge2x),\qquad
 b_*=\frac{.31-2e}{x}\in[0,.1] .
\]
These use \(a\le5/32,\ |D|\le.16,\ x\ge6.39\).
For \(2\le v\le3\) we claim \(t\ge v+b_*\).
Indeed,
\[
 vD\le 2e+.185+5a.
\]
Above \(Y\), use \(D\le e+.025\), \((v-2)e\le.11\).
Up to \(Y\), use \(vD\le.18\), \(e\ge-.11\), \(x\le20\),
and \(ax\ge.975\). Also \(b_*D\le .16b_*\le a\).
Consequently \(vD+b_*x+b_*D\le .495+6a\), proving the claim
after multiplication by \(a\). This argument uses the same
post-jump \(e\) on both ranges. For \(v\ge3\), monotonicity in
\(w\) gives \(t\ge3\).

We record the precise terminal profile bounds:
\begin{align}
 t(\kappa-g_-(t))&\ge 2.94P(y)+1.4b'
 \quad(0\le y\le1,\ 0\le b'\le .1,\ t\ge2+y+b'),\label{eq:inc-pay}\\
 tG(t)&\le .615\quad(t\ge3),\qquad t h(t)\le .28\quad(t\ge0).
 \label{eq:inc-longpay}
\end{align}
Here is the small additional finite check for \eqref{eq:inc-pay}.
The left side is nondecreasing from \(2\), so test at
\(u=2+y+b'\le3.1\). For \(2\le u\le2.01\),
\(m_-(u)>.735\) by \eqref{eq:inc-slope}, since
\(g_-(u)\ge\kappa-(u-2)\) and \(g_+(u-1)=2/(u-1)-\kappa\).
This gives at least \(1.47(u-2)\).
The right side of \eqref{eq:inc-pay} is bounded above by each of
\[
 1.47(u-2),\qquad 1.225(u-2)+.07875 ;
\]
for the second use \(y^2\ge y-1/4\) and \(b'\le .1\).
For \(804\le n\le1240\) compare the lower enclosure of
\((n/400)(\kappa-g_-(n/400))\) with the first affine expression
at \(u=(n+1)/400\) for \(n<940\), and the second thereafter.
These are the integer inequalities in \texttt{MomentPayCells}.
For \eqref{eq:inc-longpay}, \(tG(t)\) decreases above \(3\) by
the delayed equations, and the grid gives \(3G(3)\le.615\).
The \(h\)-bound follows directly from its definition.

If \(2\le v\le3\), take \(y=v-2\) in \eqref{eq:inc-pay}.
As \(K\ge0\), the negative correction can only improve the
terminal shortfall bound. Since \(t h(t)a^2\le .30/x^2\),
\eqref{eq:inc-directed} gives the lower supply
\[
 \frac{w}{N}C_p(s,N)
 \ge \frac{w}{w+.5+6a}
       \left(2.94 P(y)+1.4 b_*-.30/x^2\right).
\]
The expression in parentheses is nonnegative, and even replacing
the prefactor by \(.89\) pays \eqref{eq:inc-cost}. Indeed
\(.89\cdot2.94>2.6\), \(P(y)\ge0\), and
\[
 1.246(.31-2e)-.267/x-2.6(.11-e)
 =.10026+.108e-.267/x>0
\]
by \(e\ge-.11\) and \(x\ge6.39\).
Finally, for \(v\ge3\) both signs are active and
\[
 \frac{w}{N}\big(C_p(1,N)-C_p(s,N)\big)
 \le tG(t)+2a^2t h(t)
 \le .615+.56(5/32)^2<.63 .
\]
Together with \eqref{eq:inc-prime-credit}, this proves
\eqref{eq:inc-target} and hence Lemma~\ref{lem:rough}.

\paragraph{Verification boundary.}
Appendix~\ref{app:certificates} describes the exact finite
certificates. In the formal proof \texttt{MomentNear} and
\texttt{MomentTailControls} give \eqref{eq:inc-comp};
\texttt{MomentTransfer} and \texttt{MomentChain} implement
the signed step. \texttt{MomentConcrete} and \texttt{MomentActual}
link the finite ramp and infinite schedule. The five inputs to
\texttt{NumericalInputs.sieve} are the local logarithm enclosures,
Euler normalization, its rational bracket, the count estimates, and
this schedule. The count estimates and schedule use the identical
function \(E\). Finite tables are checked by integer inequalities
and their real-variable interpretation is proved separately. The
argument does not take a floating-point margin, a search program's
success flag, or a numerical sample of signed intervals as a premise.

\section{Relation to previous statements}\label{sec:context}

The question concerns the number of factors needed to cover a
\emph{product}. It does not require a different multiple for each input.
Erd\H{o}s and Sur\'anyi studied both questions in their original paper
\cite{ES1959}. The original inputs may include \(1\); deleting it
does not change the target product, and can only decrease the required cap.
For the product question, let $\tau(A,I)$ be the minimum
size of a subset of $I$ whose product is divisible by the product of $A$.
Write $g(n)$ for the supremum of $\tau(A,I)$ over sets of $n$ distinct
integers at least $2$ and runs of $\max A$ consecutive positive integers.
This is the least universal cap. A single exact cardinality for all
instances would not work: the inputs $\{2,\ldots,n+1\}$ allow only
$n+1$ sites, whereas other instances require more than $(2-\varepsilon)n$
sites for each fixed $\varepsilon>0$ and all sufficiently large $n$
\cite{ES1959,E1992}. Within a run of length $W$, however, any valid
choice of at most $2n$ sites can be enlarged to exactly $\min(2n,W)$
by adjoining unused sites.

Erd\H{o}s \cite[pp.~34--35]{E1992} distinguished the asymptotic question
from the bound $g(n)\le 2n$. The distinction lies in the quantifiers.
Later upper bounds include Chen's explicit linear bounds \cite{Chen708},
the bound \(6n+\pi(12n)\) in \cite{TripodoSix}, and Lee's
\((3.46+o(1))n\) bound \cite{Lee346}.
The Lean theorem of \texttt{begcdn} \cite{begcdn708,begcdnReceipt}
gives, for every $\varepsilon>0$, a threshold $n_0(\varepsilon)$ beyond
which $g(n)\le(2+\varepsilon)n$. A preprint by
\texttt{troeger-antigravity} and Tr\"oger \cite{Troeger708} states the
bound $2|A|$ for every sufficiently large width $W$ and every
$A\subseteq\{2,\ldots,W\}$ in a positive run of that width. This gives
the exact coefficient for all sufficiently large $n$, since
$\max A\ge n+1$. The preprint does not specify an effective threshold.

Here the bound holds for every width, with no threshold on $n$.
The lower bound above shows that no smaller constant can replace
$2$ uniformly. This does not assert that $g(n)=2n$.

The sieve comparison is related to the study of integers free of small
prime factors \cite{Buchstab1937} and to interval sieves for
Jacobsthal's function \cite{OpenAIJacobsthal}. The distinction here is
that a single surviving integer need not suffice: the number of survivors
must meet a prescribed demand in \emph{every} translate. We establish
the comparison directly, without invoking an asymptotic remainder
estimate from either source.

\section*{Proof artifacts and disclosure}
The \href{https://github.com/jjtripodo-lgtm/erdos-708-unrestricted}{companion repository}
specifies the Lean and Mathlib versions and gives replay instructions
for the exact theorem. In the checked
formalization, the direct cover, the bound for \(g\), and the signed
product statement depend only on \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}.
AI systems assisted with mathematical exploration, formalization,
verification, and drafting. No human proof verification is claimed.
No AI system is listed as an author.

\appendix
\section{Elementary prime estimates and normalization}
\label{app:normalization}

The constants in the sieve have two different origins. A finite family of
floor inequalities controls the error uniformly beyond the arithmetic
cutoff. A limiting argument identifies the constant in the prime product;
no rate of convergence from that argument is used. We give both proofs.
Here \(Y=250000\), \(H_n=\sum_{j=1}^n1/j\),
\(\gamma=\lim(H_n-\log n)\), and \(\kappa=e^{-\gamma}\).
Write \(\Lambda(p^a)=\log p\) for primes \(p\) and \(a\ge1\), with
\(\Lambda=0\) elsewhere. For real \(X\ge1\) set
\[
 \begin{aligned}
 \psi(X)&=\sum_{d\le X}\Lambda(d),\quad
 E(X)&=\sum_{d\le X}\frac{\Lambda(d)}d-\log X+\gamma,\\
 F(X)&=\int_1^X E(v)\,\frac{dv}{v},\quad
 B(X)&=\sum_{d\le X}\frac{\log d}{d}-\frac{\log^2 X}{2}.
 \end{aligned}
\]

\subsection{From floor inequalities to the three estimates}

\begin{lemma}\label{lem:floor-uniform}
For all real \(X\ge Y\),
\[
 |E(X)|\le .11,\qquad -.292\le B(Y)-F(X)\le-.231,\qquad
 .916X\le\psi(X)\le1.081X.
\]
\end{lemma}

\begin{proof}
First \(\psi(X)\le1.4X\) for every \(X\ge1\). Indeed,
\(L_n=\operatorname{lcm}(1,\ldots,n)\) satisfies
\(L_n\mid L_m\binom nm\) for \(m=\lceil n/2\rceil\):
each prime has at most one power in \((m,n]\), and this power gives a
unit in the factorial valuation of the binomial coefficient.
The integer test \(L_n^{125}\le2^{252n}\) for \(1\le n\le125\)
is reproduced by starting at \(L_0=1\) and replacing \(L\) by
\(Ln/\gcd(L,n)\) at each step. For \(n\ge126\) it follows inductively
from \(252m+125n\le252n\). Take logarithms and use
\(\psi(n)=\log L_n\) and \(252\log 2<175\).

Define the positive functional
\[
 T_X(f)=X^{-1}\sum_{d\le X}\Lambda(d) f(X/d).
\]
Use the three test functions \(f_E(t)=t\),
\(f_F(t)=t(H_{\lfloor t\rfloor}-\log t)\), and \(f_P(t)=1\),
whose respective linear terms have coefficients \(r=1,\gamma,0\).
Since \(\sum_{d\mid n}\Lambda(d)=\log n\), interchanging finite sums gives
\[
 T_X(f_E)-\log X=E(X)-\gamma,\quad
 T_X(f_F)-\gamma\log X=B(X)-F(X),\quad
 T_X(f_P)=\psi(X)/X .
\]
In the middle identity one uses
\(F(X)=\sum_{d\le X}(\Lambda(d)/d)\log(X/d)-\tfrac12\log^2X+\gamma\log X\).
As \((\log t)/t\) decreases for \(t\ge Y\), comparison with its integral
gives \(0\le B(Y)-B(X)\le(\log Y)/Y<28/Y\).

Consider the two kernels of width \(k\ge1\)
\[
 A_k(t)=\lfloor t/k\rfloor,\qquad
 D_k(t)=\sum_{j\le t/k}(1-jk/t)
       =A_k(t)-\frac{k A_k(t)(A_k(t)+1)}{2t}.
\]
Associate to each kernel its slope \(s\) and constant \(b\):
\[
 (s_A,b_A)=\left(\frac1k,\frac{-\log k-1}{k}\right),\qquad
 (s_D,b_D)=\left(\frac1{2k},\frac{-\tfrac12\log k-\tfrac34}{k}\right).
\]
For \(K=A_k,D_k\) one has
\[
 \big|T_X(K)-s_K\log X-b_K\big|\le14/Y.
\]
In fact, putting \(z=X/k\), the divisor identity gives
\(XT_X(A_k)=\sum_{n\le z}\log n\); for \(D_k\) it gives the same sum
with weights \(1-n/z\), hence its average over cutoffs in \([0,z]\).
The first sum differs from \(\int_0^z\log u\,du\) by at most
\(1+\log X\): use the upper and lower rectangles on \([1,\lfloor z\rfloor]\)
and the last incomplete interval, or \(z(1-\log z)\le1\) if \(z<1\).
The averaged error has the same bound. Divide by \(X\) and use monotonicity
of \((1+\log X)/X\).

For a sign \(\sigma\in\{1,-1\}\) choose a sum \(P=\sum c_i K_i\)
from the data below, and write \(s=\sum c_i s_i\), \(b=\sum c_i b_i\),
\(M=\sum|c_i|\). The certificate uses \(\delta=1/4000000\) and checks
\[
 |s-r|\le\delta,\qquad \sigma(f(t)-P(t))\le e\quad(1\le t\le300).
\]
To obtain an exact slope, replace \(P\) by \(Q=P+(r-s)A_1\).
The compact error increases by at most \(300\delta\).
For \(t>300\), a bound on \(\sigma(f-Q)\) is
\[
 d=R+\delta+\sum_{A}(\sigma c_i)_+
       +\sum_D\left(\frac{\sigma c_i}{2}
                     +\frac{k_i(-\sigma c_i)_+}{2400}\right),
 \qquad (u)_+=\max(u,0),
\]
where \(R=0,.58,\sigma\) for \(E,F,P\), respectively.
Indeed \(s_A t-A_k(t)=\{t/k\}\) and
\(s_D t-D_k(t)=\tfrac12-k\{t/k\}(1-\{t/k\})/(2t)\).
For the harmonic term let \(h_n=H_n-\log n-1/(2n)\).
The trapezoid error for \(1/t\) on \([n,n+1]\) gives
\(1/(6(n+1)^3)\le h_{n+1}-h_n\le1/(6n^3)\).
Summing by integral comparison yields
\[
 \frac1{12(n+1)^2}\le\gamma-h_n
     \le\frac1{12n^2}+\frac1{6n^3}.
\]
At \(n=1000\) this gives \(.57721564\le\gamma\le.57721571\);
at \(n=\lfloor t\rfloor\ge300\), using \(0\le\log(t/n)\le1/n\),
it gives \(|f_F(t)-\gamma t|\le.58\).

All six \(d\)'s are nonnegative. The part with \(X/d'>300\)
in the defining sum for \(T_X\) has weight at most \(1.4/300\).
Applying the kernel bounds to \(Q\) thus gives
\begin{equation}\label{eq:floor-price}
 \sigma\big(T_X(f)-r\log X\big)
 \le \sigma b+\delta+(M+\delta)\frac{14}{Y}
        +1.4\left(e+300\delta+\frac{d}{300}\right).
\end{equation}
The following table gives upper bounds; the last column bounds the
right side of \eqref{eq:floor-price}. The middle column is explained below.
\[
\begin{array}{c|r|r|r}
 f,\sigma & e & \text{grid upper bound} & \text{total upper bound}\\ \hline
 E,+ & .00005 & .000001 & -.47124\\
 E,- & .01205 & .011385 &  .68206\\
 F,+ & .00870 & .008567 & -.23200\\
 F,- & .00005 & .000001 &  .29010\\
 P,+ & .00005 & .000001 & 1.08057\\
 P,- & .00005 & .000001 & -.91623
\end{array}
\]
Together with the three identities and the bound on \(B(Y)-B(X)\)
these inequalities prove the lemma.
\end{proof}

\paragraph{Reproducing the six inequalities.}
The data here use rounded coefficients, with slack checked anew, to
keep the printed certificate short. Each entry \(a:b\) means
\(k=|a|/2\), \(c=b/10^8\), and kernel \(A\) for \(a>0\) or \(D\) for \(a<0\).
Each of the six lists continues on the indented lines.
For \(j=2,\ldots,600\), freeze all floor values at \(t=j/2\):
\(m_i=\lfloor j/|a_i|\rfloor\) and \(n=\lfloor j/2\rfloor\).
Compute
\[
 U=\sum_i c_i m_i,\qquad W=\sum_{D} c_i k_i m_i(m_i+1)/2 .
\]
For \(i=64j,\ldots,64(j+1)\), set \(t=i/128\) and take the maximum of
\(\sigma(f(t)-U+W/t)\), using \(H_n\) in \(f_F\) even at the right endpoint.
This gives the grid column. To cover the intervening real points,
multiply the discrepancy by \(t\); the kernel part becomes affine.
The second derivatives of \(tf_E,tf_P,tf_F\) are \(2,0,2(H_n-\log t)-3\),
respectively, of absolute value at most \(3\) since
\(\log(n+1)\le H_n\le1+\log n\). Interpolation adds at most
\(3/(8\cdot128^2)\) after dividing by \(t\ge1\), less than the slack in
each row. Both one-sided values at a jump are thus accounted for.

For exact arithmetic, sum \(H_n\) rationally. For \(x=2^a u\), \(1\le u<2\),
use \(\log x=a\log2+\log u\), evaluating both logarithms by
\(2\sum_{i=0}^{23}z^{2i+1}/(2i+1)\), \(z=(u-1)/(u+1)\)
(with \(u=2\) for \(\log2\)). Add the interval
\([0,2z^{49}/(49(1-z^2))]\) for the tail. Substitute the two bounds for
\(\gamma\) when testing the slope. This specifies only rational
comparisons, including those for the last column.
{\scriptsize
\begin{verbatim}
E+ 2:100000000 -2:150000000 -3:100000000 4:-100000000 -4:-50000000 -5:100000000
   6:-100000000 -6:-33333333 7:-16666667 10:-100000000 -10:-60000000 11:-6666667
   12:100000000 14:-82089061 -14:-17992891 15:-44746 16:-5200415 17:-3111802 19:-84196
   20:95928088 21:15361668 22:-32337802 23:-42938163 24:-20425943 25:-2474088 26:-5103455
   28:52074284 29:2210974 30:41164201 31:-1126057 32:2067516 33:6245929 34:-13830932
   35:5892819 37:-45107646 38:-10586929 42:8536597 43:-15361267 47:-10547251 48:-6202330
   52:5103455 53:732694 54:19178887 55:4821257 56:17819008 57:-1476266 58:-247982
   60:-12308031 -60:-211367694
E- 2:87500000 -2:187500000 -3:50000000 4:-86866004 -4:-43205968 5:507197 -5:29475835
   6:-83318510 -6:-66592551 -7:33492578 8:2614723 9:1053593 10:-86216089 -10:-50855866
   -11:11167644 12:36253796 14:-25126989 15:103002 16:-3432783 18:-1746095 20:34710990
   21:-461936 22:-24649423 23:184883 24:-8748226 25:-2360279 26:-22887298 28:23591909
   30:22741631 31:-2661318 34:-6624622 35:-6353824 36:-4644027 37:-8463985 38:-13254298
   39:1341893 40:7042110 42:22012420 43:-13792244 44:7288480 52:6456902 55:-463625
   57:3920583 -60:118412653
F+ 2:100000000 -2:-14464720 3:-4312959 -3:-86944468 4:-625886 -4:-12562365 5:-271803
   -5:-38591601 6:2016378 -6:54723102 -7:-45950202 8:33966 -8:10595337 9:2056398
   -9:21251153 10:1344561 12:-360848 13:-344660 14:-223821 15:1245516 16:2983008
   18:-1850304 19:-669766 20:-756514 21:696518 22:348927 23:536965 24:1064556 25:-83967
   30:-795291 31:-166347 32:-946700 34:396634 35:367801 36:1123063 37:292456 38:661189
   39:1436533 44:105799 47:268963 48:-539524 49:353573 50:-14755 52:193425 53:424822
   54:20966 56:177217 57:514492 58:544247 60:913739 -60:-2366469
F- 2:100000000 -2:-32459299 -3:-89599147 -4:38672074 5:-266930 -5:-89691453 -6:100054700
   7:272209 -7:-38535244 -8:-24680109 9:-150439 -9:-867731 10:266930 -10:42879698 11:488313
   12:224985 -12:-21936823 13:-795686 14:-760522 15:266930 -15:23035885 16:3112266
   17:430932 18:563069 19:187502 20:-1258485 21:-272209 23:73678 24:-126025 26:795686
   27:230196 28:488313 29:579446 32:-2537683 33:-1372476 34:-430932 35:101255 36:462130
   37:136394 39:234684 -42:-4131343 45:-192677 48:-300865 51:-88175 53:-385929 54:-47270
   55:-256519 57:119785 59:267508 60:403529
P+ 2:100000000 4:-100000000 6:-100000000 10:-96391419 11:-3608581 12:100000000
   14:-100000000 20:96391419 22:-21351755 23:-39990639 24:-21398179 25:-13650845
   26:-8867890 27:1560515 28:56597734 29:5421303 30:41679759 33:3608581 34:-18428711
   37:-42790337 38:-11030649 39:-3403259 42:18897271 43:-18283979 46:-10440580 47:-4886100
   48:-3654847 52:12203846 54:12080697 56:20446291 60:-5990610 -60:-230191519
P- 2:100000000 4:-100000000 6:-100000000 10:-100000000 12:40296952 13:-2906161 14:-37390791
   -18:-39276897 20:43639340 21:-1227403 22:-35270683 23:1397202 24:-1102556 25:-4374683
   26:-28366808 27:1007100 28:27790157 29:-277031 30:27048276 31:-3448969 32:-1189637
   34:-7141058 35:-7557483 36:-8493291 38:-19990168 39:4337303 40:11264631 42:31403907
   43:-19796602 44:14256132 47:-942847 52:9023180 55:-4553675 57:4870206 58:149814
   -60:153179899
\end{verbatim}
}

\subsection{Identifying both constants}

Here are short proofs of the two limiting identities. The same
constant appears because both arguments involve
\[
 \int_0^\infty e^{-u}\log u\,du=-\gamma .
\]
Indeed, replace \(e^{-u}\) by \((1-u/m)_+^m\), dominated by \(e^{-u}\).
The integral is then \(m(\log m-H_{m+1})/(m+1)\), by substituting
\(u=mv\) and integrating by parts using
\((1-(1-v)^{m+1})/(m+1)\) as primitive. Dominated convergence proves
the assertion.

\paragraph{The prime product.}
Put \(V_n=\prod_{p\le n}(1-1/p)\).
By Lemma~\ref{lem:floor-uniform},
\(\sum_{d\le x}\Lambda(d)/d=\log x+O(1)\) for \(x\ge2\).
Partial summation with \(1/\log x\) now gives
\[
 J(x)=\sum_{2\le d\le x}\frac{\Lambda(d)}{d\log d}
     =\log\log x+C+O(1/\log x),
\]
since the bounded error has an integrable weight \(1/(x\log^2x)\).
For \(h>0\), unique factorization and absolute convergence give
\[
 \log\sum_{n\ge1} n^{-1-h}
   =\sum_{p,a\ge1}\frac{1}{a p^{a(1+h)}}
   =\int_0^\infty J(e^{u/h})e^{-u}\,du ,
\]
where \(p\) ranges over primes. By integral comparison the left side is
\(-\log h+o(1)\). On the right the range \(u<h\log2\) contributes
zero; substituting the asymptotic formula on the rest gives
\(-\log h+C-\gamma+o(1)\). Indeed the integrated error is bounded by
a constant times \(h\int_{h\log2}^\infty e^{-u}\,du/u=o(1)\).
Thus \(C=\gamma\). The difference \(-\log V_n-J(n)\) tends to zero:
the omitted geometric tails for \(p\le\sqrt n\) cost at most \(2/n\)
per prime and for \(p>\sqrt n\) at most \(2/p^2\) per prime.
This proves \(V_n\log n\longrightarrow\kappa\) without any prime
distribution theorem.

\paragraph{The two delay profiles.}
Set \(g_-(t)=\kappa\) for all \(t\le2\) and
\(g_+(t)=2/t-\kappa\) on \([19/20,2]\). The constant lower profile
has \(m_-=M_-=0\) strictly below \(2\), as used in the short-child
comparisons. Successive integration on unit intervals defines
unique continuous profiles by
\[
 (t g_\pm(t))'=-g_\mp(t-1)\quad(t>2).
\]
The initial formula for \(g_+\) continues to \(3\).
Write \(H(t)=t(g_-+g_+)(t)\) and
\(\omega(t)=\kappa-(g_-(t)-g_+(t))/2\).
On \([1,2]\) we have \(H=2\), \(\omega=1/t\); thereafter
\[
 H'(t)=-H(t-1)/(t-1),\qquad (t\omega(t))'=\omega(t-1).
\]
Differentiating and checking at \(2\) gives
\((t-1)H(t)=\int_{t-1}^{t}H(v)\,dv\). A first zero is therefore
impossible. Hence \(H\) is positive and nonincreasing, and
\(H(t)\le H(t-1)/(t-1)=(g_-+g_+)(t-1)\) for \(t\ge2\).

On \([k,k+1]\), \(k\ge2\), integration expresses \(\omega(t)\) as
a convex combination of \(\omega(k)\), with weight \(k/t\), and values
on \([k-1,k]\). The ranges are nested; removing the common weight
\(k/(k+1)\) at \(\omega(k)\) shows that their diameters decrease by
a factor at most \(1/(k+1)\). Thus \(\omega(t)\to L\) with
\(t|\omega(t)-L|\to0\).
For \(s>0\) set \(A(s)=\int_1^\infty e^{-st}\omega(t)\,dt\).
Integrating the last delay equation by parts, including the initial
segment where \(t\omega(t)=1\), gives
\[
 -sA'(s)=e^{-s}(1+A(s)),\qquad
 \log(1+A(s))=\int_s^\infty e^{-u}\frac{du}{u}.
\]
All operations at positive \(s\) are justified by \(1/2\le\omega\le1\).
A further integration by parts gives
\(\log s+\log(1+A(s))\to-\gamma\) as \(s\downarrow0\).
Since \(sA(s)\to L\) by dominated convergence after the change
\(u=st\), we have \(L=\kappa\).

Finally \(t(g_--g_+)(t)\to0\). If either profile first vanished,
the other would be positive there, since \(H>0\). On the following
unit interval the vanishing profile times \(t\) would decrease strictly
below zero, forcing the other profile to stay positive. Repeating on
successive intervals would keep the difference times \(t\) bounded
away from zero, a contradiction. Both profiles are consequently positive
and nonincreasing, as required. The limiting arguments here identify
constants only; the finite inequalities used in the sieve do not
depend on a numerical rate for either limit.

\section{Finite certificates and their verification}
\label{app:certificates}

The two cutoffs have different purposes. At \(600\) the finite signed
sieve supplies the initial error bounds for the continuous comparison.
At \(Y=250000\) the arithmetic estimates for the prime product and its
correction pass from a finite calculation to inequalities valid on an
unbounded interval. Neither cutoff restricts the length or the translation
of the interval in the theorem. We describe the obligations checked at
these interfaces. All terminating decimals in this appendix denote
rationals.

\subsection{Arithmetic conventions}

Write \(S=10^{16}\), \(\gamma\) for Euler's constant, and
\(\kappa=\exp(-\gamma)\). A lower or upper integer entry \(b\) in the
sieve and prime tables represents \(b/S\). For example, to bracket
\(\log n\) for \(n\ge1\), put \(k=\lfloor\log_2 n\rfloor\).
For \(y\le x\le2y\), \(y>0\), set
\[
 v=\left\lfloor\frac{S(x-y)}{x+y}\right\rfloor,\qquad
 b_0=v,\qquad b_{i+1}=\left\lfloor\frac{b_i v^2}{S^2}\right\rfloor,
 \qquad
 L(x,y)=\sum_{i=0}^{19}\left\lfloor\frac{2b_i}{2i+1}\right\rfloor .
\]
The logarithm enclosure used in the prime enumeration is
\[
 l_n=L(n,2^k)+kL(2,1),\qquad h_n=l_n+10000(k+1),
 \qquad l_n\le S\log n\le h_n .
\]
The last inequality follows from the two bounds for the logarithm
series with argument \((x-y)/(x+y)\le1/3\), including the rounding
errors in the recurrence (\texttt{SlimSeries}, \texttt{SlimAllLog}).
In particular the displayed padding is not an empirical tolerance.
The normalization checks give
\[
 5614589688958881\le S\kappa\le5614595303608086,\qquad
 .57\le\gamma\le .58 .
\]

\begin{center}
\small\raggedright
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{.25\linewidth}p{.32\linewidth}p{.34\linewidth}@{}}
\toprule
Certificate & Exact domain & Obligation discharged\\
\midrule
\texttt{SlimRun}, \texttt{SlimAlt}
 & \(109\) prime rows through \(599\); \(0\le j\le192\)
 & Signed error recurrence, power tail and short and long comparisons\\
\texttt{MomentRaw}
 & \(800\le j<3600\) and \(380\le j<3600\)
 & Two sets of local inequalities on cells of width \(1/400\)\\
\texttt{RampFullTrace}
 & \(22044\) primes through \(Y\)
 & Ordered enumeration, product and correction updates, weighted sums\\
\texttt{StampTrace}
 & \(22191\) prime powers; \(185\) consecutive pages
 & Bounds for the centered sum and prime count over all integers from \(41\) to \(Y\)\\
\texttt{FloorComplete}
 & Three pairs of signed inequalities
 & Inputs to the floor estimates for every real \(X\ge Y\)\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Signed sieve through 600}

Let \(V(p)=\prod_{q\le p}(1-1/q)\), with products indexed by primes.
For real \(r\) and \(T>0\), let \(C_p(r,T)\) count the integers in
\([r,r+T)\) divisible by no prime at most \(p\), and set
\(D_p(r,T)=V(p)-C_p(r,T)/T\). At a prime \(p\), removing its multiples
gives the exact update
\[
 D_p(r,T)=D_{p-1}(r,T)-p^{-1}D_{p-1}(r/p,T/p).
\]
This identity uses real endpoints even when the original data are
integral. The two columns \(F_j,U_j\) bound \(S D_p,-S D_p\),
respectively, \emph{whenever} \(4\log T\ge j\), not just at equality.

For clarity, one transition from the preceding row to the row for \(p\)
is as follows. Let \(H,H'\) be the old and new upper entries for
\(SV\), updated by \(H'=\lceil H(p-1)/p\rceil\); the lower entry uses
the floor. Put \(s=\lceil4h_p/S\rceil\). For \(j\ge s\),
\[
 F'_j=\min\{H',F_j+\lceil U_{j-s}/p\rceil\},
 \qquad U'_j=U_j+\lceil F_{j-s}/p\rceil.
\]
For \(j<s\), use \(F'_j=H'\) and \(U'_j=U_j+\lceil H/p\rceil\).
The initial row at \(2\) uses \(F_j=U_j=
\lceil S(100000/128402)^j\rceil\), obtained from the error in counting
odd integers. Two further entries bound the same signed errors multiplied
by \((\log T/48)^8\) for \(\log T\ge48\). Initialize both by
\(F_{192}=U_{192}\): the function \(e^{-w}(w/48)^8\) decreases for
\(w\ge48\) and equals \(e^{-48}\) at the initial endpoint.
In their update the contribution
from the opposite sign is bounded by the larger of its old tail entry
and its entry at \(192-s\), multiplied by
\[
 \frac{1}{p}\left(\frac{48S}{48S-h_p}\right)^8
\]
and rounded upwards. These alternatives distinguish whether or not the
child length is itself in the tail.

The signed comparison uses the direct parity argument at \(2\).
For odd \(p\) and \(p^2<N<p^3\), the positive demand is bounded by
products of two distinct primes greater than \(p\); at \(3\) it is
empty. For the other rows the cost used in the final proof is
\texttt{Slim.altCost} in \texttt{SlimAlt}, not the earlier price also checked by
\texttt{SlimChecks}. The long comparison includes \(N=p^3\).
Since \(600\) is composite, the last row supplies the bounds at \(600\).
The profile checks in \texttt{MomentRaw} concern a different variable:
the two active ranges begin at \(2\) and \(19/20\), respectively.
\texttt{MomentNear} converts the rational inequalities into bounds on
whole cells; \texttt{MomentFull} uses a separate analytic estimate from
\(9\) onwards.

\subsection{Arithmetic interfaces at \texorpdfstring{\(Y\)}{Y}}

For \(600\le n\le Y\) define
\[
 R(n)=\frac{64}{1000}\sum_{600<p\le n}\frac1p .
\]
The checked update leaves \(R\) unchanged at composite indices and
adds \(.064/p\) at a prime \(p>600\). Its other obligations are
\[
 \frac3{20}\le\frac{V(600)}{\kappa}\le\frac5{32},\qquad
 \log p\le\frac{\kappa}{V(p-1)},\qquad
 \frac{\kappa}{V(p)}\le\log p+.06,\qquad
 .041\le R(Y)\le .043 ,
\]
where the inequalities involving \(p\) hold at every prime
\(600<p\le Y\). With \(\Lambda\) the von Mangoldt function, put
\[
 \begin{aligned}
 E(X)&=\sum_{d\le X}\frac{\Lambda(d)}d-\log X+\gamma,\\
 F(X)&=\sum_{d\le X}\frac{\Lambda(d)}d\log(X/d)
          -\tfrac12\log^2 X+\gamma\log X,\\
 B(X)&=\sum_{d\le X}\frac{\log d}{d}-\tfrac12\log^2 X .
 \end{aligned}
\]
The endpoint checks are
\[
 |E(Y)|\le .001,\qquad -.262\le B(Y)-F(Y)\le-.259.
\]
The weighted prime-power sums are grouped by prime base. For the
ordinary sum in \(B\), \texttt{RampActualAnchor} uses the first
\(1000\) terms and the certified bound
\[
 \left|B(Y)-B(1000)+\tfrac12
 \left(\frac{\log1000}{1000}-\frac{\log Y}{Y}\right)\right|
 \le .000003 .
\]
Thus the ordinary sum need not be recomputed term by term to \(Y\).
The uniform inputs beyond the cutoff are different: the floor
certificates yield \(|E(X)|\le .11\),
\(-.292\le B(Y)-F(X)\le-.231\) and
\(.916X\le\sum_{d\le X}\Lambda(d)\le1.081X\) for \(X\ge Y\).
In particular the tighter endpoint estimates are not extrapolated.

\subsection{Verification between consecutive prime powers}

It is important to check \(E(n)\) between primes, not merely at primes
or at the endpoint. The integer certificate lists pairs \((p,e)\) in
strictly increasing order of \(p^e\), checking primality, \(e>0\) and
\(p^e\le Y\). Completeness follows by cardinality. The separate prime
enumeration checks the gaps as well as the listed primes, including
the final gap after \(249989\). It gives \(22044\) primes. A proper
power has \(p\le500\) and \(2\le e\le17\), since \(2^{18}>Y\).
Filtering this rectangle by primality and \(p^e\le Y\) gives \(147\)
entries. This upper bound on the number of proper powers suffices:
the strictly increasing list already contains \(22044+147\) valid
values. This is the argument of \texttt{StampEnumeration}.

At the mark \(u=p^e\), increase the count \(c\) by one if \(e=1\)
and leave it unchanged otherwise. Add \(\lfloor l_p/u\rfloor\) and
\(\lceil h_p/u\rceil\) to the lower and upper running sums \(A_-,A_+\),
respectively, initially zero. Let \(v\) be one less than the next
mark, or \(Y\) for the last mark. Both \(\pi(n)=c\) and the sum
bracketed by \(A_-/S,A_+/S\) are constant on \([u,v]\).
For every cell with \(v\ge41\) the replay checks \(u\ge41\) and
\[
 \begin{aligned}
 100A_{+}+47S&\le100l_u,&100h_v&\le100A_{-}+68S,\\
 10c h_v&\le13uS,&9vS&\le10c l_u .
 \end{aligned}
\]
Monotonicity of the logarithm and the bracket for \(\gamma\) give
\(|E(n)|\le .11\) and \(.9n\le\pi(n)\log n\le1.3n\) throughout
the cell. The smaller prime-count table supplies the upper estimate
from \(5\) and the lower from \(27\) below this range.

For completeness, put \(P(n)=\pi(n)\log n\) and
\(\psi(n)=\sum_{d\le n}\Lambda(d)\). The powers of one prime contribute
at most \(\log n\), so \(\psi(n)\le P(n)\). For the upper estimate,
induct from \(1000\) simultaneously on
\[
 P(n)-\psi(n)\le n/5+1300,\qquad P(n)\le1.3n .
\]
The first initial bound follows from the second and \(\psi\ge0\).
At a prime the new logarithmic term cancels, and a proper power
can only decrease the difference. Thus its increment is at most
\(\pi(n)\log(1+1/n)\le1/5\), since \(\log1000>6.5\).
The second bound follows from the cells through \(Y\), and thereafter
from \(1.081n+n/5+1300\le1.3n\). The lower estimate follows there
from the lower bound for \(\psi\). This explains the passage from
the finite check to the all-integer interface \texttt{Counts}.

\subsection{Scope of the formal check}

The finite calculations are proofs by kernel reduction of integer
predicates; external programs that produce the tables are not premises.
\texttt{StampCompose} links their interpretations to the analytic
schedule, and \texttt{StampActual} specializes the normalization and
floor certificates. The final module \texttt{Unrestricted708}
discharges the remaining arithmetic data. Its declarations
\texttt{cover}, \texttt{two\_n} and \texttt{signed} state existence,
the bound for the least covering size, and the signed interval
version, respectively. The declarations \texttt{main},
\texttt{parts\_i} and \texttt{parts\_ii} also check the corresponding
asymptotic and exact formulations of the two Formal Conjectures
drafts. They do not assert upstream acceptance.

The source check used Lean 4.31.0-rc1 (commit \texttt{fd0099491569}) with the matching Mathlib environment
and \texttt{--trust=0}. The axiom reports for these six declarations
list only \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The public source was also rebuilt module by module with Lean 4.35.0-rc2
(commit \texttt{11acb17ec6b0}), pinned Mathlib \texttt{065356127b1d},
and \texttt{--trust=0}; the same six axiom reports passed.

\end{document}